\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{accent}{HTML}{096861}
\hypersetup{colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={An asymmetric plane dual for zonality and cozonality},pdfauthor={Daniel Cahill}}
\newtheorem{theorem}{Theorem}
\title{An asymmetric plane dual for zonality and cozonality}
\author{Daniel Cahill\\Independent researcher\\
\href{https://orcid.org/0009-0009-0829-9389}{ORCID: 0009-0009-0829-9389} \quad
\href{https://daniel-cahill.drakokorian.chatgpt.site/}{Research portfolio}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Bowling and Low asked whether the underlying graphs of a plane graph
and its plane dual can have asymmetric absolute and conditional zonality
properties. We answer affirmatively by exhibiting a four-vertex loopless
multigraph with two direct edges and two length-two paths between the
same pair of vertices. Its underlying graph is conditionally zonal,
whereas the underlying graph of one of its actual plane duals is
absolutely cozonal.
\end{abstract}

\section{Definitions and question}
A zonal labeling of a plane graph is an assignment of labels
$1,2$ in $\mathbb Z_3$ to its vertices such that over the distinct
vertices incident with each region the labels sum to zero. A cozonal
labeling assigns the same two labels to regions, with zero sum over
the distinct regions incident with every vertex. The graph is
absolutely zonal (respectively absolutely cozonal) if every plane
embedding has the corresponding labeling, and conditionally so
if at least one embedding does and another does not.

Bowling and Zhang~\cite{bz} introduced the absolute and conditional
zonality distinction. Bowling, Xie and Low~\cite{bxl} studied
cozonality and proved the fixed-embedding duality, as well as
absolute cozonality for bridgeless cubic maps. The latter is a
prior result, not a new general cozonality theorem here.

The question of Bowling and Low~\cite[Problem 5.2, p.~6]{bl}
allows either a plane graph with absolutely zonal underlying graph
and conditionally cozonal underlying dual, or the reverse asymmetry.
Their terminology expressly permits parallel edges and loops.
We exhibit the reverse asymmetry using loopless multigraphs.

\begin{theorem}
There is a connected plane graph $H$ such that the underlying
graph of $H$ is conditionally zonal and the underlying graph
of its plane dual $H^*$ is absolutely cozonal.
Both underlying multigraphs have four vertices and six edges.
\end{theorem}

\section{The underlying graph and its embeddings}
Let $G$ have four vertices $x,y,a,b$. There are two direct
edges $e_0,e_1$ from $x$ to $y$, and two paths
$A=xay$, $B=xby$. These four paths are internally disjoint.
Embed them along four distinct meridians of a sphere joining north
and south poles $x,y$, inserting the intermediate vertices
on the meridians for $A,B$. This constructs actual crossing-free
embeddings, which become plane embeddings by removing an interior
point of any region.

For the first embedding $H$, order the meridians cyclically as
$e_0,A,e_1,B$. In order, the four boundary vertex sets are
\[
 \{x,y,a\},\quad\{x,y,a\},\quad\{x,y,b\},\quad\{x,y,b\}.
\]
The repeated sets belong to different regions. Every region has
exactly three boundary vertices, so assigning label one to every
vertex is zonal.

For a second embedding $J$ of the same graph, use the order
$e_0,e_1,A,B$. The region boundary sets now are
\[
 \{x,y\},\quad\{x,y,a\},\quad\{x,y,a,b\},\quad\{x,y,b\}.
\]
A zonal labeling would satisfy $\ell(x)+\ell(y)=0$ in the first
region and $\ell(x)+\ell(y)+\ell(a)=0$ in the second.
This forces $\ell(a)=0$, which is prohibited. Thus $J$ is not
zonal, and $G$ is conditionally zonal.

\section{The actual dual and its absolute property}
Number the regions of $H$ in cyclic order as $F_0,F_1,F_2,F_3$.
The two edges along $A$ join $F_0$ to $F_1$ in the dual, $e_1$
joins $F_1$ to $F_2$, the two edges along $B$ join $F_2$ to $F_3$,
and $e_0$ joins $F_3$ to $F_0$. These are exactly the edges of
the actual plane dual, found by crossing the six primal edges.
The underlying dual graph is a four-cycle with two opposite
sides doubled. It is cubic and bridgeless, connected and without
a cut vertex.

The cited result of Bowling, Xie and Low~\cite[Corollaries 6.5
and 7.2]{bxl} gives its absolute cozonality. Here this also has
a direct short verification for every embedding. Each vertex has
three incident edges and hence three cyclic angles, and no
incident edge is a bridge. If two angles at a degree-three
vertex had the same region, the edge between them would have
that region on both sides. But each edge lies on a cycle (a
four-cycle or a two-edge cycle), whose Jordan curve separates
the two sides. Hence every vertex has three distinct incident
regions. Giving label one to all regions yields zero modulo
three at each vertex, in every embedding. This proves the
asserted absolute property and answers Problem~5.2.

\section{Finite rotation-system correspondence}
For an explicit combinatorial check, number the six edges
$e_0,e_1,xa,ay,xb,by$ by $0,1,2,3,4,5$. Darts of edge $e$
are $2e,2e+1$ with reversal interchanging them; the first dart
runs in the written direction. Use vertex numbers $0,1,2,3$
for $x,y,a,b$. Let $r$ be the cyclic rotation permutation at
vertices, and $\alpha$ the reversal. Face orbits are cycles
of $r\alpha$.

The two actual meridian rotations are:
\[
\begin{array}{c|l|l}
 &H&J\\\hline
x&(0,4,2,8)&(0,2,4,8)\\
y&(1,11,3,7)&(1,11,7,3)\\
a&(5,6)&(5,6)\\
b&(9,10)&(9,10)
\end{array}
\]
Their face orbits have precisely the boundary vertex sets
in Section~2. Each has four face cycles and satisfies Euler's
equation $4-6+4=2$. In the standard orientable rotation-system
correspondence for connected graphs, this is genus zero.
The actual dual shares edge reversal and has vertex-rotation
permutation $r\alpha$, with its vertex classes the primal
face orbits.

Number the good face orbits by their least dart $0,1,2,3$.
Then the successive darts in the dual stars are
$(0,11,9)$, $(1,4,6)$, $(2,7,5)$, $(3,8,10)$.
There are two cyclic orders per three-dart star, independent
of a choice of starting dart. Thus there are sixteen possible
dual rotation permutations. The choice of each of these
four cycles or its reverse describes every orientable embedding
on the given darts; genus-zero rotations are exactly those with
four face cycles. Taking bit $i$ to be one for the listed
orientation at dual vertex $i$, these masks are $0,6,9,15$.
Each has three distinct incident faces at every vertex.
This finite rotation verification establishes the same
all-embedding property directly for the witness. It does
not substitute independently chosen incidence data for a
genuine embedding or omit embeddings with different cyclic
orders.

\section*{Proof verification}
The accompanying Lean~4 project checks the literal dart multigraph,
the two actual spherical rotations, the induced actual dual and
all cyclic orders of the dual stars. The theorem
\texttt{Bowling.original} proves the existence assertion with
looplessness, connectivity, Euler-spherical rotations, the dual
relation and both labeling properties. In particular,
\texttt{dual\_\allowbreak rot\_\allowbreak classify} proves that arbitrary valid dual
rotations are among the sixteen choices; the kernel checks
\texttt{dual\_\allowbreak choice\_\allowbreak faces} for every choice and its genus-zero
hypothesis. This is a finite exhaustive certificate for the
specific witness, not a finite test of a broader all-graph theorem.
The ordinary sphere-rotation correspondence is the mathematical
interpretation of this literal finite model. Lean~4.19.0 and
Mathlib commit \texttt{c44e0c8e} are pinned; a clean source-only
build and audit at trust level zero succeeded. The 69 named
declarations use only standard Lean axioms or none, and the final
existence theorem uses \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. No user axioms, placeholders or native
untrusted decision procedures are used.

\section*{AI-use disclosure}
This research was directed by Daniel Cahill. AI assistance was used
in developing and checking the proof, preparing the manuscript and
implementing the accompanying formalization.

\end{document}